\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amssymb,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P03},pdfsubject={DOI: 10.5281/zenodo.23309603},pdfkeywords={CF Dependence, P03, 10.5281/zenodo.23309603}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}

\newcommand{\Gal}{\operatorname{Gal}}

\begin{document}
\title[Arithmetic resolution of critical polynomials]{Local factor profiles and arithmetic resolution of Chebyshev--Lucas critical polynomials}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23309603}{10.5281/zenodo.23309603}.}
\date{13 October 2026}
\begin{abstract}
We study rational factors of
\(A_d(X)=\sum_j(-1)^j\binom d{2j+1}X^j-1\).
These polynomials describe the nonzero critical points of a Chebyshev
factorization defect.  In a perfect-power branch, the dyadic Newton polygon
organizes a hypothetical rational factor into cyclotomic classes.
We prove a high-precision product formula for these classes and use an
archimedean norm bound to force complete cyclotomic levels.  Lagrange inversion
then gives a formula for every sufficiently small inverse-root moment:
the large local block length disappears, leaving a rational combination of
cyclotomic logarithmic signatures.  At a prime $p\ge5$ with
$v_p(G)=v_p(d-2)=1$, the first signature is tested by moment
$(p-1)/2$; when that signature vanishes but the next does not, the first
nonintegral prediction occurs at $(p+1)/2$.
We include all denominator and height estimates needed to turn the prediction
into an obstruction to a rational factor.  A single argument proves the
irreducibility of $A_{(4758+7180\nu)^{1795}}$ and
$A_{(746+1148\nu)^{287}}$ for every integer $\nu\ge0$.
For prime exponents, the first logarithmic signature yields an additional
conditional irreducibility criterion and a non-Wieferich family $A_{2^p}$,
$p\ge23$. The final section gives an explicit signature-cover principle,
without replacing its assumptions by finite enumeration. Finally, we
distinguish moment order from residual precision: the first residue layer
is finite even when the sequence of moments is infinite.
\end{abstract}
\maketitle

\section{The question and the mechanism}
For $d\ge3$ set $m=\lfloor(d-1)/2\rfloor$ and
\begin{equation}\label{eq:Ad}
 A_d(X)=\sum_{j=0}^m(-1)^j\binom d{2j+1}X^j-1.
\end{equation}
The substitution $X=\tan^2\theta$ gives
\begin{equation}\label{eq:trig}
 A_d(\tan^2\theta)+1=
 \frac{\sin(d\theta)}{\sin\theta\cos^{d-1}\theta}.
\end{equation}
Thus $A_d=0$ is the nonzero stationary equation for
$\cos^d\theta-\cos(d\theta)$.  The universal characteristic-function
profile, its maximum and equality cases are proved in the companion
paper~\cite{P01}; none of those probabilistic theorems is reproved here.
Our question is arithmetic: which collections of these critical points can
be the roots of a rational factor?

A Newton polygon can restrict the sizes of local factors without deciding
which of them can belong to one rational polynomial.  This distinction is
particularly visible when $d$ is a perfect power.  There the first dyadic
approximation can coincide with the constant term of a putative factor,
and a further invariant is needed.  We use inverse-root power sums.  After
multiplication by a suitable power of the constant term, such a sum is an
integer.  The local classes predict that integer to very high dyadic
precision, while a different prime can make the prediction nonintegral.

The resulting argument has three steps.  First, an explicit local product
formula and a norm estimate turn a factor into complete cyclotomic levels.
Second, one coefficient identity computes all low moments of those levels.
Third, a denominator and height bound promotes a local approximation to an
exact equality, to which an odd-prime obstruction applies.  Local
factorization, formal inversion and rational reconstruction are classical
instruments; see~\cite{GMN,Gessel,BHKS}.  The assertions here concern their
specific combination for~\eqref{eq:Ad}, including its error and height bounds.
They do not claim a general new algorithm for rational factorization.

\begin{theorem}\label{thm:main}
For every integer $\nu\ge0$, the two polynomials
\[
 A_{(4758+7180\nu)^{1795}}(X),\qquad
 A_{(746+1148\nu)^{287}}(X)
\]
are irreducible over $\Q$.
\end{theorem}
Their exponents are not cutoffs selected from a finite factorization range.
They arise from the divisibilities
\begin{gather*}
 359\mid 5^5-2\cdot4^5,\qquad 5\mid359^{359}-2\cdot358^{359},\\
 41\mid 7^7-2\cdot6^7,\qquad 7\mid41^{41}-2\cdot40^{41}.
\end{gather*}
Section~\ref{sec:applications} explains why these relations create two profiles
that survive the first signature.  The third and fourth moments, respectively,
separate them.  No assertion about their full Galois groups is made.

\section{The polynomial and its local blocks}\label{sec:local}
We normalize every valuation by $v_p(p)=1$ and use $v_p(0)=+\infty$.
A factor over $\Q$ will be chosen primitive in $\Z[X]$.

\begin{proposition}\label{prop:structure}
The polynomial $A_d$ is primitive, with constant term $d-1$.  Its leading
coefficient is $(-1)^m$ for odd $d$ and $(-1)^m d$ for even $d$.
For the Lucas sequence $U_0(P,Q)=0$, $U_1(P,Q)=1$,
$U_{j+1}=P U_j-Q U_{j-1}$, one has
\[
 A_d(X)+1=U_d(2,1+X).
\]
All $m$ roots of $A_d$ are simple and positive.  Moreover
\begin{equation}\label{eq:sum-recip}
 \sum_{A_d(x)=0}\frac1x=\frac{\binom d3}{d-1}<d^2.
\end{equation}
If $4\mid d$, then $A_d(1)=-1$.
\end{proposition}
\begin{proof}
Taking the odd part of the binomial expansion gives
\[
 2z\bigl(A_d(-z^2)+1\bigr)=(1+z)^d-(1-z)^d.
\]
The two bases have sum $2$ and product $1+X$ when $z^2=-X$;
this proves the Lucas identity and~\eqref{eq:trig}.
The extreme coefficients are immediate.  For even $d$, their absolute
values $d-1$ and $d$ are coprime, proving primitivity; odd $d$ is monic
up to sign.  Formula~\eqref{eq:sum-recip} is the first inverse-root
Newton identity.  The value at $1$ follows from~\eqref{eq:trig} at $\pi/4$.

For the root count, let $\Phi(\theta)$ denote the right side of
\eqref{eq:trig}.  It begins at $d>1$, is greater than $1$ at $\pi/(2d)$,
and is zero at $\pi/d$.
Each later complete positive lobe of $\sin(d\theta)$ in $(0,\pi/2)$
has zero values at its endpoints and has $\Phi>1$ at its midpoint,
so it contributes two crossings of $1$.  If $d\equiv1$ or $2\pmod4$,
the final positive lobe ends at $\pi/2$ and $\Phi$ tends to $+\infty$;
its midpoint, or its limiting midpoint, has value above $1$, so it
contributes one further crossing in its first half.  Writing $d=4b+j$, the counts
for $j=0,1,2,3$ are respectively
$1+2(b-1)$, $1+2(b-1)+1$, $1+2(b-1)+1$, and $1+2b$.
They equal $m$; the case $d=3$ is the first crossing alone.
The crossings occur in disjoint intervals.  The degree is $m$, so these
are all roots and each is simple.  Every conjugate of a root is again
a root of $A_d$, so its number field is totally real.
\end{proof}

Real-rootedness is not used as an irreducibility test.  It will control
all power sums of an unknown factor at the archimedean place.  The local
information is different.

\begin{proposition}[dyadic segment and odd-index reduction]\label{prop:two}
For even $d$, put $a=v_2(d)$ and $m=d/2-1$.  The Newton polygon of
$A_d$ at $2$ is the segment from $(0,0)$ to $(m,a)$, with every
interior coefficient strictly above it.  Every local factor degree is
therefore divisible by $m/\gcd(a,m)$.  In particular,
$\gcd(a,m)=1$ implies irreducibility over $\Q$.
For odd $d$,
\[
 A_d(X-1)\equiv X^m-1\pmod2.
\]
\end{proposition}
\begin{proof}
For odd $j$, $\binom dj=(d/j)\binom{d-1}{j-1}$ has valuation
at least $a$.  The endpoint coefficients have valuations $0$ and $a$,
which proves the segment assertion.  A factor containing $b$ roots
has constant-to-leading coefficient valuation $ba/m\in\Z$, yielding
the divisibility.  Equivalently this is the single-slope Newton theorem.
Modulo $2$ the Lucas recurrence gives $U_{2r}=0$ and
$U_{2r+1}(2,1+X)=(1+X)^r$.  Substituting $X-1$ proves the last assertion.
\end{proof}

\begin{proposition}[the two neighboring prime directions]\label{prop:odd}
Let $p$ be odd and $E_b=(p^b-1)/2$.
If $v_p(d-1)=a\ge1$, the negative-slope part of the Newton polygon
of $A_d$ has vertices $(E_b,a-b)$, $0\le b\le a$.
If $d$ is even and $v_p(d)=a\ge1$, the negative-slope part for
$X^m A_d(1/X)$ has the same vertices.
Each segment gives an irreducible local block of degree
$p^{b-1}(p-1)/2$, since its height is one.
For $d=k p^a$ with $p\nmid k$, the exact reduction is
\begin{equation}\label{eq:divisor-reduction}
 A_d(X)+1\equiv
 (-X)^{(p^a-1)/2}\bigl(A_k(X)+1\bigr)^{p^a}\pmod p,
\end{equation}
where $A_1=0$ and $A_2=1$ in this identity.
\end{proposition}
\begin{proof}
In the first case, for $1\le i\le E_a$,
\[
 \binom d{2i+1}=\frac{d(d-1)}{2i(2i+1)}\binom{d-2}{2i-1},
 \qquad
 v_p\binom d{2i+1}=a-v_p(i(2i+1)).
\]
The last binomial coefficient is a unit because $d-2\equiv-1\pmod{p^a}$
and $2i-1<p^a$.  The first abscissa where the valuation can drop to
$a-b$ is $E_b$; a point of that height farther right lies above the
increasing-slope polygon.  All subsequent coefficients are integral,
so there is no later negative slope.
For the reversed polynomial, its first $E_a+1$ coefficients, up to
sign, are $\binom d{2i+1}$ and their valuations are
$a-v_p(2i+1)$.  The same first abscissae give the asserted polygon.
The standard factorization theorem for Newton polygons
\cite{GMN} separates the slopes.  On a height-one
segment of length $L$, every factor degree is divisible by $L$;
hence the slope block is irreducible.
Finally $(1+z)^{kp^a}\equiv(1+z^{p^a})^k\pmod p$.
Taking the odd part and dividing by $2z$ proves
\eqref{eq:divisor-reduction}; it requires no separability assertion
about the other residual factors.
\end{proof}

\begin{corollary}\label{cor:eisenstein}
For every odd prime $p$, $A_{p+1}$ is Eisenstein at $p$.
\end{corollary}
\begin{proof}
The constant term is $p$, the leading coefficient is $\pm(p+1)$,
and every intermediate coefficient is divisible by $p$.
\end{proof}

\section{Why dyadic classes inherit a product}\label{sec:inherit}
We now isolate the complete argument needed when the dyadic segment
alone does not suffice.  Assume $4\mid d$ and set
\begin{equation}\label{eq:parameters}
 a=v_2(d),\quad m=d/2-1,\quad G=\gcd(a,m),\quad
 Q=m/G,\quad h=a/G.
\end{equation}
Thus $G,Q$ are odd and $\gcd(Q,h)=1$.
There is a unique $t=2^h\rho\in\Q_2$ with $t^G=d$ and $\rho$ odd:
raising an odd $2$-adic unit to an odd power is an automorphism.
Define
\begin{equation}\label{eq:Phi}
 \Phi(w)=\frac1d\sum_{j=0}^m\binom d{2j+1}w^j,
 \qquad \Psi(w)=\Phi(w)^{1/G},\quad \Psi(0)=1.
\end{equation}
The coefficients of $\Phi$ are $2$-integral, because
$\binom d{2j+1}/d=\binom{d-1}{2j}/(2j+1)$.
It is monic and palindromic, with $\Phi(0)=1$ and $\Phi(-1)=0$.
Under $w=-1/X$, the equation $A_d(X)=0$ becomes
\begin{equation}\label{eq:w}
 w^m=d\Phi(w).
\end{equation}

\begin{lemma}[classes]\label{lem:classes}
Over the unramified field $K_2=\Q_2(\mu_G)$ the roots of
\eqref{eq:w} split into $G$ classes, indexed by $\zeta\in\mu_G$:
\[
 w^Q=\zeta t\Psi(w).
\]
Each class contains exactly $Q$ roots and is irreducible over $K_2$.
Every rational factor of $A_d$ consequently selects a union of complete
classes.  Its class set is invariant under the local Frobenius
$\zeta\mapsto\zeta^2$.
\end{lemma}
\begin{proof}
The principal series $\Psi$ has $2$-integral coefficients.  The series
$w\mapsto w\Phi(w)^{-1/m}$ has linear term $w$ and an inverse with
$2$-integral coefficients.  It is an analytic bijection on the open
unit disk.  Its $Q$-th power is $w^Q/\Psi(w)$, so the class is obtained
by evaluating the inverse at the $Q$ distinct roots of $u^Q=\zeta t$.
They all have valuation $h/Q$.  They form a degree-$Q$ polynomial over
$K_2$: its elementary symmetric functions are invariant under the
Galois action and converge in $K_2$.  Since the value group of $K_2$
is $\Z$ and $\gcd(Q,h)=1$, any factor containing $b$ of these roots
would require $bh/Q\in\Z$, hence $Q\mid b$.
The class is therefore irreducible.  The union and Frobenius assertions
follow by restricting a rational factor to $K_2$.
The roots of unity of order dividing $G$ form an unramified set.
Hence descent to $\Q_2$ groups exactly the Frobenius orbits of these
classes: an irreducible factor of $Y^G-1$ over $\F_2$ of degree $b$
corresponds to an irreducible factor of $A_d$ over $\Q_2$ of degree $Qb$.
Indeed, after adjoining $\mu_G$ each class is transitive, while Frobenius
is transitive on the classes of one orbit.  Their union is therefore
one $\Q_2$-orbit.
\end{proof}

For example, at $G=3$ the only proper rational factor degrees are
$Q,2Q$, and at $G=5$ they are $Q,4Q$: over $\F_2$,
$(Y^G-1)/(Y-1)$ is irreducible in these two cases.

The special precision comes from the shifted roots of $\Phi$, not from
a generic Hensel bound.

\begin{lemma}[shifted roots and a coefficient gap]\label{lem:gap}
Write the roots of $\Phi$ as $\beta_i-1$.  One $\beta_i$ is zero,
and every other one has $v_2(\beta_i)=1$.
For $j\ge1$, expand at $u=\infty$
\[
 \prod_i(1-\beta_i/u)^{j/G}
    =\sum_{n\ge0}e_n(j)u^{-n}.
\]
Then $e_0(j)=1$ and $v_2(e_n(j))\ge n$.  In particular,
\begin{equation}\label{eq:cj}
 c_j=[w^{jQ-1}]\frac{\Psi(w)^j}{1+w}
 \quad\hbox{satisfies}\quad v_2(c_j-1)\ge jQ.
\end{equation}
\end{lemma}
\begin{proof}
The roots of $\Phi$ are
$w=((\xi-1)/(\xi+1))^2$, where $\xi^d=1$ and
$\xi\notin\{1,-1\}$, with reciprocal pairs identified.
Hence $\beta=2(\xi^2+1)/(\xi+1)^2$.
The pair $\xi=\pm i$ gives $\beta=0$.
If the order has a nontrivial odd part, both $\xi+1$ and $\xi^2+1$
are units. Indeed, in residue characteristic two, $1-\eta$ is a unit
for every root of unity $\eta$ whose order has a nontrivial odd part;
apply this to $\eta=-\xi$ and $\eta=-\xi^2$ (their odd parts
are still nontrivial).  If the order is $2^b$, $b\ge3$, their valuations are
$2^{1-b}$ and $2^{2-b}$, respectively, so $v_2(\beta)=1$ again.
For completeness the latter valuations follow because
$\Phi_{2^b}(1)=2$, all primitive $2^b$ roots are conjugate, and
$1+\xi$ has the same valuation as $1-\xi$.

Since $j/G\in\Z_2$, each binomial coefficient in the product is
$2$-integral; each degree-$n$ term contains $n$ factors $\beta_i$.
This proves the bound on $e_n$.
With $u=1+w$ the chosen branch satisfies
\[
 \frac{\Psi(w)^j}{1+w}
 =\sum_{n\ge0}e_n(j)(1+w)^{jQ-1-n}.
\]
The term $n=0$ contributes $1$ to $w^{jQ-1}$; the terms
$1\le n<jQ$ contribute zero.  Every remaining term has valuation
at least $jQ$.  The series converges coefficientwise, which proves
\eqref{eq:cj}.
\end{proof}

\begin{lemma}[analytic evaluation of formal inversions]\label{lem:analytic-inversion}
Let $H(w)\in1+w\Z_2[[w]]$ and let $r$ be odd. The compositional
inverse $w(u)$ of $u=wH(w)^{-1/r}$ lies in $u\Z_2[[u]]$ and converges
for $v_2(u)>0$. The formal Lagrange identities for $w(u)^k$ and
$\log(1+w(u))$ remain valid when evaluated at such $u$; finite sums over
roots of $u^Q=\zeta t$ may be interchanged with the resulting series.
\end{lemma}
\begin{proof}
The fractional powers of $H$ have $2$-integral coefficients because
$r$ is odd. Compositional inversion of a series $u+O(u^2)$ with
$2$-integral coefficients also has $2$-integral coefficients, by
recursive coefficient comparison. Hence $w(u)$ converges for
$v_2(u)>0$ and has positive valuation. Moreover
$\log(1+w)=\sum_{j\ge1}(-1)^{j+1}w^j/j$ converges there since
$jv_2(w)-v_2(j)\longrightarrow+\infty$. The formal Lagrange coefficient identities hold coefficientwise.
For each fixed $u$ with $v_2(u)>0$, the terms of the composed logarithmic
series have valuations at least $jv_2(u)-v_2(j)$ and thus tend to
$+\infty$. Consequently the composed series converges $2$-adically,
and its finite-degree coefficient regroupings may be evaluated and
summed in either order. A finite sum over
the $Q$ roots preserves convergence; summing their powers selects
exactly those exponents divisible by $Q$. In the applications below $r=m$,
and all substituted roots satisfy $v_2(u)=h/Q>0$.
\end{proof}

\begin{proposition}[inherited product]\label{prop:inherit}
If $U_\zeta=\prod_{w\text{ in class }\zeta}(1+w)$, then
\[
 \log U_\zeta=\sum_{j\ge1}\frac{(\zeta t)^j}{j}c_j.
\]
For any Frobenius-invariant union $Z$ of classes, set
$R_Z(T)=\prod_{\zeta\in Z}(1-\zeta T)$.  Then
\begin{equation}\label{eq:product-inherit}
 \prod_{\zeta\in Z}U_\zeta
 \equiv\frac{\epsilon}{R_Z(t)}\pmod{2^{Q+h}},
 \qquad \epsilon\in\{1,-1\}.
\end{equation}
\end{proposition}
\begin{proof}
Lagrange inversion, in the form of~\cite[Theorem 2.1.1]{Gessel},
and Lemma~\ref{lem:analytic-inversion}, applied to
$w=u\Phi(w)^{1/m}$ and $\log(1+w)$, followed by summing
over the $Q$ roots of $u^Q=\zeta t$, keeps precisely the powers $u^{jQ}$.
It gives the displayed logarithmic identity.
By Lemma~\ref{lem:gap} the difference from
$\sum_{j\ge1}(\zeta t)^j/j=-\log(1-\zeta t)$ has valuation at least
$Q+h$, since $j(Q+h)-v_2(j)\ge Q+h$.
For a Frobenius-invariant union, both products are in $\Q_2$ and
in $1+2\Z_2$.  Their quotient has logarithm divisible by $2^{Q+h}$.
Here $Q+h\ge2$.  The logarithm is an isometry on $1+4\Z_2$,
and its kernel on $1+2\Z_2$ is $\{1,-1\}$.
This proves~\eqref{eq:product-inherit}, including its sign.
\end{proof}

\section{From a rational factor to whole cyclotomic levels}\label{sec:levels}
From now on assume additionally that $d=s^G$ for an integer $s\ge2$,
with the $G$ of~\eqref{eq:parameters}; thus $t=s$.
If $F\in\Z[X]$ is a primitive factor of $A_d$, put $D=|F(0)|$.
Since $A_d$ is primitive and $A_d(1)=-1$,
\begin{equation}\label{eq:factor-values}
 D\mid d-1,\quad D\le d-1,\quad F(1)=\pm1,
 \quad \prod_{F(x)=0}(1-1/x)=\pm D^{-1}.
\end{equation}
Consequently Proposition~\ref{prop:inherit} gives
$R_Z(s)\equiv\pm D\pmod{2^{Q+h}}$.
The following explicit norm bound is the step from a local coincidence
to a rational identity.

\begin{lemma}[rationality threshold]\label{lem:height-product}
If
\begin{equation}\label{eq:product-budget}
 \bigl((s+1)^G+d-1\bigr)^{\varphi(G)}<2^{Q+h},
\end{equation}
then $R_Z(s)=\pm D$.
\end{lemma}
\begin{proof}
The difference is an algebraic integer in $K=\Q(\mu_G)$.
If nonzero, its norm is a nonzero integer divisible by $2^{Q+h}$:
$2$ is unramified in $K$ and the chosen prime above $2$ has at least
that valuation.  Each complex conjugate has absolute value at most
$(s+1)^G+D$.  The norm therefore has absolute value strictly less
than $2^{Q+h}$ under~\eqref{eq:product-budget}, a contradiction.
\end{proof}

\begin{lemma}[whole levels]\label{lem:levels}
Let $G\ge3$ be odd, $s\ge2$, and $s^G\equiv2\pmod\ell$ for every
prime $\ell\mid G$.  If $R_Z(s)$ is rational, then $Z$ is a union
of complete primitive root-of-unity levels.
\end{lemma}
\begin{proof}
Fix $e\mid G$, $e>1$.  The primitive-divisor theorem of
Zsigmondy~\cite{Zsigmondy} gives a prime $r$ such that $s$ has order
exactly $e$ modulo $r$.  Its exceptions for $s^e-1$, with $s\ge2$,
are at even exponents (or $e=1$), so none occurs here.
Moreover $r\nmid G$: otherwise $s^G$ would be $1$, not $2$,
modulo $r$.
At any prime $\mathfrak r$ above $r$ in $\Q(\mu_G)$, reduction is
injective on $\mu_G$.  Exactly one factor $1-\zeta s$, with $\zeta$
primitive of order $e$, has positive valuation.  The group
$\Gal(\Q(\mu_G)/\Q)$ carries this distinguished root to every primitive
$e$-th root, and carries the corresponding valuation with it.
Rationality of $R_Z(s)$ forces equal valuations at conjugate primes.
Thus either all or none of that level is selected.  The level $e=1$
is a singleton and requires no primitive-divisor theorem.
\end{proof}
The congruence assumption in Lemma~\ref{lem:levels} is automatic
in the perfect-power applications below: $G\mid m=d/2-1$ implies
$d=s^G\equiv2\pmod G$, hence $s^G\equiv2\pmod\ell$ for
every prime $\ell\mid G$.

A factor is now encoded by a set $\mathcal S\subseteq\{e:e\mid G\}$.
Its roots may be numerous, but its entire class set is
$Z_{\mathcal S}=\bigcup_{e\in\mathcal S}\mu_e^{\rm prim}$.
Define
\begin{equation}\label{eq:signature}
 J_q(y)=\left(y\frac d{dy}\right)^q\frac{y}{1-y},\qquad
 Z_q(\mathcal S)=\sum_{e\in\mathcal S}\sum_{f\mid e}
       \mu(e/f) f^{q+1}J_q(s^f).
\end{equation}
M\"obius inversion gives, as rational functions,
\[
 Z_q(\mathcal S)=\sum_{\zeta\in Z_{\mathcal S}}J_q(\zeta s).
\]
For instance, summing the formal series
$J_q(y)=\sum_{j\ge1}j^q y^j$ over all $f$-th roots keeps only
multiples of $f$, giving $f^{q+1}J_q(s^f)$.
The identities can be evaluated $2$-adically since $v_2(s)>0$;
archimedean estimates below concern the rational functions, not a
power series evaluated outside its convergence disk.

\section{Moments, denominators and arithmetic resolution}\label{sec:moments}
Write $\gamma_j=[z^j]\Phi(z)=\binom d{2j+1}/d$.
For $k\ge1$ and $0\le q<k$, put
\begin{equation}\label{eq:Ckq}
 C_{kq}=\frac{k}{(q+1)!G^{q+1}}[z^k](\log\Phi(z))^{q+1},
 \qquad T_k(\mathcal S)=\sum_{q=0}^{k-1}C_{kq}Z_q(\mathcal S).
\end{equation}
Only $\gamma_1,\ldots,\gamma_k$ enter this expression.
The block length $Q$ has disappeared.  The next proposition supplies
both the missing approximation error and the conditions for promoting
this prediction to an integer.

\begin{proposition}[moment transfer]\label{prop:moments}
Let $F$ have level set $\mathcal S$, with $R_{Z_{\mathcal S}}(s)=\pm D$.
For $1\le k\le Q$, put
\[
 X_k=D^k\sum_{F(x)=0}(-1/x)^k,
 \qquad V_k=D^kT_k(\mathcal S),
 \qquad N_k=G^k k!\bigl((2k+1)!\bigr)^k.
\]
Then $X_k\in\Z$, $N_kV_k\in\Z$, and
\begin{equation}\label{eq:moment-error}
 v_2(X_k-V_k)\ge Q+h+1.
\end{equation}
Moreover
\begin{equation}\label{eq:moment-heights}
 |X_k|<d^{3k},\qquad |V_k|\le 2^{2k-1}k!d^{3k}.
\end{equation}
In particular,
\begin{equation}\label{eq:moment-budget}
 N_k(1+2^{2k-1}k!)d^{3k}<2^{Q+h+1}
 \quad\Longrightarrow\quad X_k=V_k\in\Z.
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:analytic-inversion} justifies evaluating the formal
Lagrange identity $2$-adically and exchanging its series with the finite
class sum. Thus Lagrange inversion and the class sum give
\[
 \sum_{w\text{ in class }\zeta}w^k
 =\sum_{j\ge1}(\zeta s)^j\frac{k}{j}
           [w^{jQ-k}]\Phi(w)^{j/G}.
\]
Use the coefficients $e_n(j)$ of Lemma~\ref{lem:gap}.  In
$\sum_n e_n(j)(1+w)^{jQ-n}$ the terms $k<n\le jQ$ do not contribute
to $w^{jQ-k}$.  The terms $n>jQ$ have valuation at least $jQ+1$.
The terms $n\le k$ contribute
\[
 \sum_{n=0}^k e_n(j)\binom{jQ-n}{k-n}
       =[z^k]\Phi(z)^{j/G}.
\]
The last equality follows from palindromicity:
$\Phi(z)=(1+z)^m\prod_i(1-\beta_i z/(1+z))$.
After multiplication by $k(\zeta s)^j/j$, the omitted terms have
valuation at least $j(Q+h)+1-v_2(j)\ge Q+h+1$.

For the retained coefficient,
\[
 \frac{k}{j}[z^k]\Phi(z)^{j/G}
 =\sum_{q=0}^{k-1}C_{kq}j^q.
\]
Indeed, expand $\exp((j/G)\log\Phi)$; its constant term in $j$
vanishes after extracting $z^k$, so division by $j$ is legitimate.
Summing over $j$ and the selected classes proves
\eqref{eq:moment-error}.

For integrality, the numbers $D/x$ are algebraic integers: reversing
$F$ and scaling by $D$ gives a monic integer polynomial, up to the
sign of $F(0)$.  Their rational power sum is $X_k$.
To control the predicted denominators, use instead
\[
 \frac{k}{j}[z^k]\Phi(z)^{j/G}
 =\frac{k}{G}\sum_{\ell=1}^k
 \frac{\prod_{b=1}^{\ell-1}(j/G-b)}{\ell!}
 [z^k](\Phi(z)-1)^\ell.
\]
Every coefficient in $j$ is cleared by $N_k$.
Each $J_q(\zeta s)$ has denominator $(1-\zeta s)^{q+1}$,
with an integral numerator.  Since $D=\pm\prod_{\zeta\in Z}(1-\zeta s)$
and $q+1\le k$, multiplication by $D^k$ clears these denominators
in $\Z[\mu_G]$.  The result is rational, hence an integer.

For the heights, positivity of the roots and~\eqref{eq:sum-recip}
give $|X_k|\le D^k(\sum_x1/x)^k<d^{3k}$.
Since $0<\gamma_i\le d^{2i}$,
$[z^k](\Phi-1)^\ell\le\binom{k-1}{\ell-1}d^{2k}$.
The sum of the absolute values of the coefficients of the preceding
polynomial in $j$ is at most
\[
 \frac{k}{G}2^{k-1}d^{2k},
\]
because $\prod_{b=1}^{\ell-1}(1/G+b)\le\ell!$.
For $|y|\ge2$, $|J_0(y)|\le2$ and, for $q\ge1$,
\[
 |J_q(y)|=|J_q(1/y)|
 \le\sum_{b\ge1}b^q2^{-b}\le q!2^q.
\]
Here $b^q\le q!\binom{b+q-1}{q}$.  Uniformly for $q<k$ we may
use $(k-1)!2^k$.  There are at most $G$ classes, which proves
$|V_k|\le D^k k!2^{2k-1}d^{2k}$.
Finally $N_k(X_k-V_k)$ is an integer divisible by $2^{Q+h+1}$;
\eqref{eq:moment-budget} makes its absolute value smaller than that
power of two.  It must vanish.
\end{proof}

\begin{lemma}[one size condition for all required moments]\label{lem:budget}
Suppose $s\ge2$, $d=s^G$ satisfies
\eqref{eq:parameters}, and $2^G>8G^4$.  Then~\eqref{eq:product-budget} and
\eqref{eq:moment-budget} hold for every $1\le k\le(G-1)/2$;
also all these $k$ are at most $Q$.
\end{lemma}
\begin{proof}
Let $L=\log_2d\ge G$.  Since $h\ge1$,
$Q+h>2^L/(2G)$.  Since $2^L/(G+L)$ increases for $L\ge G$, the assumed
exponential--polynomial balance $2^G>8G^4$ gives
\begin{equation}\label{eq:budget-master}
 Q+h>2G^2(G+L).
\end{equation}
The assumed inequality $2^G>8G^4$ forces $G\ge21$ (and hence
$\log_2G<G/2$), by direct comparison up to $20$ and monotonicity of
$2^x/x^4$ thereafter. The base-$2$ logarithm of the left side of
\eqref{eq:product-budget} is less than
$\varphi(G)(G+1+L)$, which is smaller than the right side of
\eqref{eq:budget-master}.
For $k\le(G-1)/2$,
\[
 \log_2 N_k\le G^2\log_2G,
 \qquad
 \log_2(1+2^{2k-1}k!)\le G^2\log_2G.
\]
These follow from $k!\le k^k$ and $2k+1\le G$.
Since $\log_2G<G/2$, the logarithm of the left side of
\eqref{eq:moment-budget} is less than
$G^3+(3G/2)L<2G^2(G+L)$.  This proves both budgets.
Lastly $m=(d-2)/2$ and $d\ge2^G$ imply $Q>(G-1)/2$.
\end{proof}
The condition $2^G>8G^4$ is a sufficient size balance, not an optimal
threshold.  It holds for every integer $G\ge21$: check $G=21$, then
note that $2^x/x^4$ is increasing for $x\ge21$.  In the applications,
the exponent is fixed by arithmetic and lies well inside this range.
These families begin at astronomically large degrees; the argument
is a uniform analytic proof for those families, not a certification of
a previously searched range of small indices.

\subsection{The first prime-visible moment}
Moment order is forced by a factorial denominator, not chosen after
trying a list of power sums.

\begin{theorem}\label{thm:depth}
Let $p\ge5$ be prime, $v_p(G)=v_p(d-2)=1$, and put $b=(p-1)/2$.
Assume $b+1\le Q$ (so the required moments are in range), and
$Z_q\in\Z_{(p)}$ for $0\le q\le b$; coefficients
$\gamma_1,\ldots,\gamma_{b+1}$ are those of
$\Phi$ in~\eqref{eq:Phi}.
If $Z_0\not\equiv0\pmod p$, then $T_1,\ldots,T_{b-1}$ are
$p$-integral and $v_p(T_b)=-1$.
If instead $Z_0\equiv0\pmod p$ and $Z_1\not\equiv0\pmod p$, then
\[
 T_1,\ldots,T_b\in\Z_p,
 \qquad v_p(T_{b+1})=-1.
\]
\end{theorem}
\begin{proof}
The formula
$\gamma_j=(d-1)\cdots(d-2j)/(2j+1)!$ gives
$v_p(\gamma_j)=1$ for $1\le j<b$ and
$v_p(\gamma_b)=v_p(\gamma_{b+1})=0$.
Only $d-2$ in these numerators is divisible by $p$; the denominator
first acquires $p$ at $j=b$.
All factorials of order at most $b+1$ that arise from expanding the
logarithm or exponential are units.
For $k<b$, every term of $(\log\Phi)^{q+1}$ contains enough small
$\gamma_j$ to cancel the $p^{q+1}$ in $G^{q+1}$.
At $k=b$, only $C_{b,0}$ has valuation $-1$; its leading contribution
is $b\gamma_b/G$.  This proves the first assertion.
At $k=b+1$,
\[
 C_{b+1,1}=\frac{(b+1)\gamma_1\gamma_b}{G^2}+u,
 \qquad u\in\Z_p,
\]
so this coefficient has valuation $-1$.  The two orders of
$\gamma_1\gamma_b$ supply that unique low-valuation contribution.
One has $v_p(C_{b+1,0})\ge-1$, whereas $C_{b+1,q}\in\Z_p$ for
$q\ge2$: $\gamma_b$ no longer fits alongside two positive degrees.
Thus $C_{b+1,0}Z_0$ is integral, and $C_{b+1,1}Z_1$ is the unique
nonintegral summand.  Cancellation is impossible.
\end{proof}

\subsection{Order is not residual precision}
\begin{proposition}\label{prop:precision}
For $y\in\F_p\setminus\{1\}$ and $q\ge1$,
\[
 J_{q+p-1}(y)=J_q(y),\qquad J_{p-1}(y)=0.
\]
Whenever the signatures are defined modulo $p$, they satisfy the
same periodicity for $q\ge1$, and $Z_{p-1}=0$.
For a fixed moment $T_k$, let
$e=\max(0,-\min_q v_p(C_{kq}))$, and suppose $Z_q\in\Z_p$.
The full sum $A_M=p^eT_k\bmod p^M$ determines the exact valuation by
\[
 A_M\ne0\quad\Longrightarrow\quad v_p(T_k)=v_p(A_M)-e.
\]
If $A_M=0$, it only gives $v_p(T_k)\ge M-e$.
\end{proposition}
\begin{proof}
Fermat's congruence in the formal series
$\sum_{j\ge1}j^q y^j$ gives the periodicity.
For $q=p-1$, the series reduces as a rational function to
$y/(1-y)-y^p/(1-y^p)$, which vanishes at the stated field elements.
The factors $f^{q+1}$ in~\eqref{eq:signature} have the same periodicity;
if $p\mid f$ they vanish in all the relevant positive exponents.
The final assertions are exactly the meaning of reducing the complete
$p$-integral sum $p^eT_k$ modulo $p^M$.
\end{proof}
For example, when $p=3$, $Z_0=Z_1=0$ in the first residue layer forces
all first-layer signatures to vanish.  This does not prove integrality
of the moments: the coefficients can have higher powers of $p$ in their
denominators.  Increasing the moment order and increasing residual
precision are therefore different questions.  Neither a vanishing
first test nor failure of a sufficient height bound implies reducibility.

\section{Two applications of one mechanism}\label{sec:applications}
Let $G=pq$ with distinct primes $p,q\ge5$.
The four cyclotomic levels are $1,p,q,pq$.
We first explain the arithmetic selection of the examples.
Suppose
\begin{equation}\label{eq:blind-conditions}
 s\equiv\frac{q}{q-1}\pmod p,\quad
 s\equiv\frac{p}{p-1}\pmod q,\quad
 s^q\equiv2\pmod p,\quad s^p\equiv2\pmod q,
\end{equation}
with nonzero displayed denominators.
The last condition and the second imply
$q\mid p^p-2(p-1)^p$; symmetrically, the third and the first imply
$p\mid q^q-2(q-1)^q$. Both congruences are required; they explain
the paired arithmetic selections in the introduction.

Write $x_1,x_p,x_q,x_{pq}\in\{0,1\}$ for a level choice.  From
\eqref{eq:signature} and~\eqref{eq:blind-conditions}, the coefficients
of $Z_0$ on these four levels are
\[
 q(-1,1,-1,1)\pmod p,
 \qquad p(-1,-1,1,1)\pmod q.
\]
If the first prime-visible tests vanish at both primes, the two
integer expressions in parentheses lie in $[-2,2]$, so their
congruences are equalities.  Consequently
\[
 x_1=x_{pq},\qquad x_p=x_q.
\]
Besides the empty and full choices, only
\begin{equation}\label{eq:two-profiles}
 \mathcal S_1=\{1,pq\},\qquad \mathcal S_2=\{p,q\}
\end{equation}
remain.  There is no need to check fourteen rows separately.
Furthermore
\begin{equation}\label{eq:Z1}
 Z_1(\mathcal S_1)\equiv
 2\frac{s}{(1-s)^2}-2q^2=-2q\not\equiv0\pmod p.
\end{equation}
The complementary profile has the opposite residue, because the
full profile has $Z_1=G^2J_1(d)\equiv0\pmod p$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For the first family take $(p,q,G)=(5,359,1795)$ and
$s=4758+7180\nu$.  The residues are
$s\equiv3\pmod5$, $s\equiv91\pmod{359}$, and $s\equiv2\pmod4$.
For the second take $(p,q,G)=(7,41,287)$ and
$s=746+1148\nu$.  Here the residues are $4$, $8$, and $2$,
respectively.  Direct modular powering gives
\[
 91^5\equiv2\pmod{359},\quad 3^{359}\equiv2\pmod5,
 \qquad 8^7\equiv2\pmod{41},\quad4^{41}\equiv2\pmod7.
\]
Thus~\eqref{eq:blind-conditions} holds in both cases,
$v_2(d)=G$ and $G\mid(d/2-1)$; the parameters of
\eqref{eq:parameters} are exactly the asserted $G$ and $h=1$.
The congruences needed at the next odd-prime digit are
\[
\begin{array}{c|cc}
 (p,q,G,s_0)&s_0^G\bmod p^2&s_0^G\bmod q^2\\ \hline
 (5,359,1795,4758)&7&41646\\
 (7,41,287,746)&30&207
\end{array}
\]
They follow by modular powering; replacing $s_0$ by $s_0+4G\nu$
does not change either residue, by the binomial theorem.
Each displayed residue differs from $2$ by exactly one factor of
the corresponding prime.  Hence
$v_p(d-2)=v_q(d-2)=1$ throughout both progressions.
Also $d-1$ and therefore $D$ are units at these primes.

Suppose a proper factor exists.  Lemma~\ref{lem:budget} supplies
both the norm threshold and every moment threshold through
$k=(G-1)/2$.  In particular it covers not just the final third or
fourth moment but also the initial moments $(p-1)/2$ and $(q-1)/2$.
Lemmas~\ref{lem:height-product} and~\ref{lem:levels} give whole levels.
All $1-\zeta s$ are units at $p,q$: a zero residue would imply
$d\equiv1$, instead of $2$, at that prime.  Thus all signatures
are integral there.
Theorem~\ref{thm:depth} and the integral transfer force
$Z_0\equiv0\pmod p$ and $Z_0\equiv0\pmod q$;
these two congruences reduce the factor to
\eqref{eq:two-profiles}.  Formula~\eqref{eq:Z1} now makes
$T_{(p+1)/2}$ have valuation $-1$ at $p$ for either profile.
Since $D$ is a $p$-unit, the same holds for $D^{(p+1)/2}T_{(p+1)/2}$,
contradicting its integral equality with $X_{(p+1)/2}$.
The final orders are $3$ for $p=5$ and $4$ for $p=7$.
\end{proof}

\section{A first-signature obstruction for prime perfect powers}\label{sec:strength-prime}
The difficult part of an arithmetic obstruction is often not the local
valuation, but proving that a hypothetical rational factor has selected an
entire cyclotomic level.  The product and height arguments above provide
precisely this bridge.  Once it is crossed, a single low moment can exclude
both proper level selections for a prime exponent.

\begin{theorem}[Prime-exponent first-signature criterion]
\label{thm:strength-prime}
Let $p\ge5$ be an odd prime satisfying
$2^{p-1}\not\equiv1\pmod{p^2}$, and let $s\ge2$ be even with
$s\equiv2\pmod p$. Put $d=s^p$ and assume
\[
 \gcd\bigl(v_2(d),d/2-1\bigr)=p.
\]
Write $Q=(d/2-1)/p$, $h=v_2(d)/p$ and $b=(p-1)/2$.
If the product budget~\eqref{eq:product-budget} and the moment
budget~\eqref{eq:moment-budget} hold at $k=b$, then $A_d$ is
irreducible over $\Q$.
\end{theorem}
\begin{proof}
The dyadic gcd hypothesis identifies $G=p$ in~\eqref{eq:parameters},
with $t=s$ and $h=v_2(s)$. The inherited-product
estimate, the product budget and Lemma~\ref{lem:levels} reduce a proper
rational factor to a nonempty proper union of primitive levels for
$G=p$.  There are only two such unions: $\{1\}$ and
$\mu_p^{\mathrm{prim}}$.

Write $s=2+pu$ with $u\in\Z$ to avoid confusing this integer with
the dyadic root $t$ used earlier. The binomial theorem gives
$s^p\equiv2^p\pmod{p^2}$. Furthermore $b+1\le Q$: since $s\ge2$,
\[
 Q=\frac{s^p/2-1}{p}\ge\frac{2^{p-1}-1}{p}
 \ge\frac{p+1}{2}\qquad(p\ge5),
\]
where the last inequality holds at $p=5$ and persists as the
exponential left side grows faster than the quadratic right side. Thus
$v_p(d-2)=v_p(2^{p-1}-1)=1$ and $v_p(G)=1$.
For the two level sets, the first logarithmic signature is
\[
 Z_0(\{1\})=\frac{s}{1-s}\equiv-2\pmod p,
 \qquad
 Z_0(\mu_p^{\mathrm{prim}})
 =p\frac{d}{1-d}-\frac{s}{1-s}\equiv2\pmod p.
\]
Every denominator $1-s^f$ with $f\mid p$ is a $p$-unit,
so the required signatures are $p$-integral.
The first case of Theorem~\ref{thm:depth} therefore gives
$v_p(T_b)=-1$ for either proper selection.
Proposition~\ref{prop:moments}, together with the assumed moment
budget, gives $D^bT_b=X_b\in\Z$.
Yet $D\mid d-1$ and $d\equiv2\pmod p$, so $D$ is a $p$-unit.
Hence $v_p(D^bT_b)=-1$, a contradiction.
\end{proof}

\begin{corollary}[A prime-index power-of-two family]
\label{cor:strength-2p}
For every odd prime $p\ge23$ which is not a Wieferich prime to base
$2$, the polynomial $A_{2^p}$ is irreducible over $\Q$.
\end{corollary}
\begin{proof}
Take $s=2$. Then $v_2(d)=p$ and
$d/2-1=2^{p-1}-1$ is divisible by $p$ by Fermat's theorem;
therefore the dyadic gcd is $p$.
For $p\ge23$, the inequality $2^p>8p^4$ holds and increases in
strength with $p$. Lemma~\ref{lem:budget} supplies both budgets,
and Theorem~\ref{thm:strength-prime} applies.
\end{proof}

This statement does not classify all exponents $n$ in $A_{2^n}$.
For composite $n$ the natural base $s=2^{n/G}$ often has higher
$2$-adic valuation; the theorem permits this only when its \emph{actual}
dyadic gcd is $G=p$.  A finite computation of surviving signatures
is useful diagnostic evidence, not an analytic substitute for the
hypotheses above.

\begin{proposition}[Conditional signature-cover principle]
\label{prop:strength-cover}
In the integer perfect-power setting $d=s^G$ of
Section~\ref{sec:levels}, assume $G>1$, the product budget, and every
moment budget used below. Suppose that for each nonempty proper union
$\mathcal S$ of primitive cyclotomic levels there is a prime $p\mid G$
with $v_p(G)=v_p(d-2)=1$, for which the relevant signatures are
$p$-integral, and either
\begin{enumerate}
\item $b=(p-1)/2\le Q$, $Z_0(\mathcal S)$ is a $p$-unit, and the
      moment budget~\eqref{eq:moment-budget} holds at $k=b$, or
\item $p\ge5$, $b+1=(p+1)/2\le Q$,
      $Z_0(\mathcal S)\equiv0\pmod p$,
      $Z_1(\mathcal S)$ is a $p$-unit, and the moment
      budget~\eqref{eq:moment-budget} holds at $k=b+1$.
\end{enumerate}
Then $A_d$ is irreducible over $\Q$.
\end{proposition}
\begin{proof}
If a proper factor exists, the product budget and whole-level
lemma select one of the stipulated $\mathcal S$. The integrality of
its signatures is automatic at any such $p$ for which
$s^f\not\equiv1\pmod p$ for each $f\mid G$: their rational
expressions have denominators made from these $p$-units.
For $p\ge5$, Theorem~\ref{thm:depth} gives a nonintegral
$T_b$ or $T_{b+1}$ respectively.  For $p=3$ in the first case,
$T_1=\gamma_1 Z_0/G$ with
$\gamma_1=(d-1)(d-2)/6$; the hypotheses imply
$v_3(\gamma_1)=0$, hence $v_3(T_1)=-1$.
In each case Proposition~\ref{prop:moments} promotes the predicted
moment to an integer after multiplication by $D^k$.
Since $D\mid d-1$ is a $p$-unit, the negative valuation remains,
a contradiction.
\end{proof}

The proposition is a theorem with an explicit finite \emph{hypothesis}
on level selections.  It is not a publication-level claim that a
computer has verified those hypotheses for every index in a searched
range; such finite evidence remains in the research archive.

\section{Scope and further questions}
The method separates three logically different statements: a local factor
has a specified block structure; a rational factor selects whole levels;
and the moment predicted by those levels must be an integer.
The norm and height inequalities are the bridges between them.
They cannot be omitted merely because the final prime-adic obstruction
is short.

The two applications establish irreducibility for particular infinite
perfect-power families.  They do not establish irreducibility of $A_d$
for every $d$, a full Galois classification, or a corresponding theorem
for every deformation of the Lucas source.
Those questions require additional arguments in the relevant companion
studies of critical invariants, deformations and global arithmetic
\cite{P08,P09,P14}.

Several precise questions remain.  Can the whole-level hypothesis be
replaced when the primitive-divisor separation is unavailable?  Which
proper level sets evade all the first prime-visible moments?  Is there
a useful structural bound on the pair of required moment order and
residual precision for a given profile?  Finally, which nearby Lucas
families retain the shifted-root valuation that produces the coefficient
gap in Lemma~\ref{lem:gap}?  The formal moment formula alone does not
answer these questions.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.


\begin{thebibliography}{99}
\bibitem{BHKS} K.~Belabas, M.~van Hoeij, J.~Kl\"uners and A.~Steel,
\emph{Factoring polynomials over global fields},
J. Th\'eor. Nombres Bordeaux \textbf{21} (2009), 15--39.
\href{https://doi.org/10.5802/jtnb.655}{doi:10.5802/jtnb.655}.
\bibitem{Gessel} I.~M.~Gessel, \emph{Lagrange inversion},
J. Combin. Theory Ser. A \textbf{144} (2016), 212--249.
\href{https://arxiv.org/abs/1609.05988}{arXiv:1609.05988}.
\bibitem{GMN} J.~Gu\`ardia, J.~Montes and E.~Nart,
\emph{Newton polygons of higher order in algebraic number theory},
Trans. Amer. Math. Soc. \textbf{364} (2012), 361--416.
\href{https://arxiv.org/abs/0807.2620}{arXiv:0807.2620}.
\bibitem{Zsigmondy} K.~Zsigmondy, \emph{Zur Theorie der Potenzreste},
Monatsh. Math. Phys. \textbf{3} (1892), 265--284.
\href{https://doi.org/10.1007/BF01692444}{doi:10.1007/BF01692444}.
\bibitem{P01} A.~Martinevski, \emph{A sharp universal profile for
multivariate characteristic-function factorization}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355587}{doi:10.5281/zenodo.23355587}.
\bibitem{P08} A.~Martinevski, \emph{Critical values, resultants and norms
of the Chebyshev defect}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355626}{doi:10.5281/zenodo.23355626}.
\bibitem{P09} A.~Martinevski, \emph{Deformations and local arithmetic of Lucas polynomial observations}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355634}{doi:10.5281/zenodo.23355634}.
\bibitem{P14} A.~Martinevski, \emph{Global irreducibility and Galois groups of Chebyshev--Lucas level polynomials}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355688}{doi:10.5281/zenodo.23355688}.
\end{thebibliography}
\end{document}